\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[sc]{mathpazo}

\usepackage{microtype}
\usepackage[a4paper,textwidth=156mm,top=26mm,bottom=25mm,headheight=15pt,headsep=12pt]{geometry}
\usepackage{xcolor,fancyhdr,titlesec,needspace}
\usepackage[unicode,colorlinks,linktocpage,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{25,51,69}
\definecolor{link}{RGB}{12,86,103}
\title{Unboundedly Many New Divisor Prefix Sums}
\author{Wen Zhang}
\date{}
\hypersetup{
  pdftitle={Unboundedly Many New Divisor Prefix Sums},
  pdfauthor={Wen Zhang},
  pdfsubject={A qualitative resolution of Erdos problem 468},
  pdfkeywords={divisor sums, congruences, sieve methods, Lean},
  linkcolor=link,citecolor=link,urlcolor=link,
  pdfdisplaydoctitle=true}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\input{glyphtounicode}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{.55em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .5ex minus .3ex}{1.1ex}
\newcommand{\step}[1]{\par\Needspace{4\baselineskip}\addvspace{1.05ex}\noindent\textbf{#1.}\enspace}
\newtheorem*{theorem}{Theorem}
\newtheorem{obstruction}{Lemma}
\newtheorem*{moment}{Lemma A}
\newtheorem*{sieve}{Lemma B}
\newcommand{\sums}{\mathcal S}
\newcommand{\cands}{\mathcal C}
\newcommand{\bases}{\mathcal B}
\newcommand{\exc}{\mathcal E}
\newcommand{\sieving}{\mathcal R_z}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\pp}{\mathbb P}
\newcommand{\erdos}{Erd\H{o}s}

\begin{document}
\thispagestyle{plain}
\makeatletter
\begin{center}
  {\fontsize{21}{25}\selectfont\bfseries\color{ink}
   \@title\par}
  \vspace{11pt}
  {\large\@author\par}
\end{center}
\makeatother
\vspace{5pt}
\begin{quotation}\small
\noindent\textbf{Abstract.}
List the divisors of \(n\) greater than \(1\) in increasing order.
Arbitrarily many of their partial sums can occur for the first time at
the same \(n\). We take \(n\) to be a square times a prime. After adding
\(1\) to each sum, a congruence modulo \(4\) rules out most earlier
occurrences. The remaining ones lead to a linear equation in two primes.
Combining this theorem with Tao's earlier result on problem~1054 gives
a qualitative resolution of \erdos{} problem~468: the number of new
sums is unbounded, and both least-preimage questions have negative answers.
\end{quotation}

\section{The question and the construction}

For a positive integer \(n\), write \(1<d_1<\cdots<d_r\) for its divisors
other than \(1\), and put
\[
 D_n=\{d_1+\cdots+d_i:1\le i\le r\}.
\]
Thus \(D_1=\varnothing\). For example, \(D_{12}=\{2,5,9,15,27\}\).
The value \(5\) has appeared already, as the only sum at \(n=5\).
Call a sum \emph{new at \(n\)} if it belongs to \(D_n\) and has never
occurred at a smaller positive integer.

\begin{theorem}
For every positive integer \(k\) there is a positive integer \(n\) such that
\[
 \left|D_n\setminus\bigcup_{1\le m<n}D_m\right|\ge k .
\]
\end{theorem}

\noindent
The first question in \erdos{} problem~468~\cite{E468} asks how large
the set of new sums can be. We prove that its size is unbounded.

\step{The two least-preimage questions}
For a sum \(t\) that occurs, put \(f(t)=\min\{n:t\in D_n\}\).
Write \(g(N)\) for the least preimage in problem~1054, where the
divisor \(1\) is included. For every positive \(t\), representability
of \(t\) here is equivalent to representability of \(t+1\) there,
and \(f(t)=g(t+1)\) whenever these are defined.
Tao~\cite{Tao} showed that the upper density of
\(\{N:g(N)\text{ is defined},\ g(N)\le\delta N\}\) is
\(O(\delta^2)\) as \(\delta\downarrow0\); Kova\v{c}~\cite{Kovac}
subsequently proved a stronger bound.
If \(f(t)\) is defined and \(f(t)\le\delta t\), then
\(g(t+1)\le\delta(t+1)\). Translation preserves upper density,
so the corresponding set for \(f\) also has upper density
\(O(\delta^2)\). Taking \(\delta>0\) sufficiently small rules out
\(f(t)=o(t)\) even on a set of natural density one on which \(f\)
is eventually defined, and hence also rules out the pointwise version.
\step{Resolution of problem 468}
Taken together, the theorem above and Tao's earlier result give a
qualitative resolution of all three questions in \erdos{} problem~468:
\begin{enumerate}
\item The number of new sums at a single integer is unbounded (the theorem
of this paper; see also Vinnor~\cite{vinnor}).
\item The assertion \(f(t)=o(t)\) for all sufficiently large integers is
false (by Tao's result).
\item The assertion \(f(t)=o(t)\) for almost all integers is also false
(by the same result).
\end{enumerate}
The first conclusion establishes unboundedness, not an exact formula
or a sharp asymptotic for the number of new sums.
The last two conclusions are from prior work; Vinnor~\cite[Theorem~1.2]{vinnor}
also proves them directly for problem~468.

\step{A square times a prime}
Add \(1\) to every prefix. A full sum is now the sum \(\sigma(n)\)
of all positive divisors. Take a large integer \(y\) and set
\[
 A=\lcm(1,\ldots,y)^2,\qquad n=AP,\qquad
 P>y\ \text{prime},\quad P\equiv1\pmod4 .
\]
As \(A\) is a square, \(\sigma(A)\) is odd. Since \(P\nmid A\),
\(\sigma(n)=(1+P)\sigma(A)\equiv2\pmod4\). The largest few divisors
\(n,n/2,n/3,\ldots\) are all multiples of \(4\). Deleting them one by
one gives a sequence of long prefixes, each with shifted sum
\(T\equiv2\pmod4\) (Section~\ref{sec:targets}).

\step{The cost of a deletion}
Divide the shifted sum by \(m\). Deleting \(m/i\) then costs \(1/i\).
At \(m=12\) the prefix \(1+2+3+4=10\) omits \(12\) and \(6\), giving
\[
 \frac{10}{12}=\frac{\sigma(12)}{12}-1-\frac12 .
\]
In general the largest divisors correspond to the smallest denominators
in \(\sigma(m)/m=\sum_{i\mid m}1/i\). The order of deletion is forced.

\step{The role of the residue}
Suppose \(m<n\) also gives \(T\). Then \(T/m>T/n\).
If the exact power \(2^s\) dividing \(m\) is small, too many denominators
are missing even from the full sum. If \(2^s\) is large and
\(4\mid\sigma(m)\), the deleted divisors sum to \(2\bmod 4\).
One of them, say \(m/i\), contains at most one factor of \(2\).
Thus \(2^{s-1}\mid i\), and no smaller denominator can remain.
Section~\ref{sec:loss} shows that either loss exceeds what we gave up
at \(n\), unless large prime factors of \(m\) compensate for it.

We count these exceptions in Section~\ref{sec:exceptions}.
When \(4\nmid\sigma(m)\), at most one odd prime occurs to odd exponent.
This leaves, up to a sparse set, integers \(m=bq\) with \(b\) a square
or twice a square and \(q\) prime. In Section~\ref{sec:equation} we use
an equation in \(P,q\) to choose one \(P\) that works for every target.

\step{Related work}
Vinnor~\cite[Theorem~1.5]{vinnor} proves \(M(X)\gg\log_3 X/\log_4 X\)
for all sufficiently large \(X\), where \(M(X)\) is the maximum number
of new sums at a single \(n\le X\) and \(\log_j\) denotes the \(j\)th
iterate of \(\log\). Vinnor also establishes linear average order and
a positive lower density of integers with no new sums.
Our independent proof of unboundedness, formalized
in Lean, uses a congruence modulo \(4\) and bounds the loss from
deleting the largest divisors.
In our subsequent paper~\cite{intervals} we improve the lower bound to
\(M(X)\gg(\log X\log\log X)^{1/6}\) and count many witnesses in every
sufficiently large dyadic interval.

\section{Many targets at one integer}\label{sec:targets}

Write \(\tau(m)\) for the number of positive divisors of \(m\), and put
\(H_j=\sum_{i=1}^j1/i\), so \(\log(j+1)\le H_j\le1+\log j\).
All logarithms are natural. Let \(y\) tend to infinity through integers
and set
\[
\begin{gathered}
 L=\log y,\qquad U=\log L,\qquad K=\lfloor L^{1/4}\rfloor,\\
 A=\lcm(1,\ldots,y)^2,\qquad R=\frac{\sigma(A)}{A},\qquad
 X=\lceil\exp(A^2)\rceil,\qquad N=2AX .
\end{gathered}
\]
Throughout Sections~\ref{sec:targets}--\ref{sec:equation}, \(y\) is a
sufficiently large integer. The threshold and all implied constants
are absolute, uniformly in the other variables in the stated ranges.
Only at the end do we also require \(K\ge k\).

The prime number theorem in arithmetic progressions~\cite{PNT} gives
\(\pi(t;4,a)\sim t/(2\log t)\) for \(a=1,3\), counting primes up to \(t\)
in the indicated class. Thus \(\pi(y)\ll y/\log y\). Each prime up to
\(y\) contributes at most \(2\log y\) to \(\log A\), and \(y^2\mid A\).
Hence
\begin{equation}\label{scales}
 A\ge y^2,\qquad \log A\ll y,\qquad
 \log X\sim\log N\sim A^2,\qquad \log\log N\sim 2\log A .
\end{equation}
The sieve in Section~\ref{sec:equation} explains the size of \(X\).
Its basic scale \(N/(\log N)^2\) is asymptotic to
\((2/A)(X/\log X)\). The factor \(1/A\) absorbs both the number
\(K\) of targets and the sieve's factor \((\log\log N)^4\).

Let \(\pp\) denote the primes. The candidate primes form the set
\begin{equation}\label{candidates}
 \cands=\{P\in\pp:X\le P\le2X,\ P\equiv1\pmod4\},
 \qquad |\cands|\sim\frac{X}{2\log X},
\end{equation}
since \(|\cands|=\pi(2X;4,1)-\pi(X;4,1)+O(1)\). The error allows
for \(P=X\) in the closed interval.

\step{How close the square comes to the full product}
Throughout, \(p\) runs over primes. Mertens' product theorem~\cite{Mertens} gives
\begin{equation}\label{mertens}
 W(t):=\prod_{p\le t}(1-1/p)^{-1}\asymp\log t,\qquad
 \sum_{p\le t}\frac1p=\log\log t+O(1).
\end{equation}
The second estimate follows by taking logarithms, since the errors in
\(-\log(1-1/p)=1/p+O(p^{-2})\) are summable. Put \(e_p=\lfloor\log y/\log p\rfloor\).
Since \(A=\prod_{p\le y}p^{2e_p}\), summing the finite geometric
series at each prime yields
\[
 R=W(y)\prod_{p\le y}\bigl(1-p^{-(2e_p+1)}\bigr).
\]
For \(p\le\sqrt y\), we have \(p^{e_p+1}>y\) and thus
\(p^{-(2e_p+1)}=p/(p^{e_p+1})^2<p/y^2\).
For \(\sqrt y<p\le y\), \(e_p=1\) and the loss is \(p^{-3}\).
The total loss in the individual factors is at most \(y^{-2}\sum_{a\le\sqrt y}a+\sum_{a>\sqrt y}a^{-3}\ll1/y\),
where \(a\) runs through positive integers. As
\(1-\prod(1-u_i)\le\sum u_i\) for \(0\le u_i\le1\),
\begin{equation}\label{gap}
 0\le W(y)-R\ll L/y,\qquad R\asymp L .
\end{equation}

\step{The target sums}
Write \(\sums(m)=\{1+s:s\in D_m\}\). Each such prefix includes \(1\)
and at least one further divisor. Fix \(P\in\cands\) and put
\(n=AP\le N\). Since \(P>y\), we have \(P\nmid A\). For \(1\le j\le K\)
put
\begin{equation}\label{targets}
 \alpha_j=\sigma(A)-AH_j,\qquad
 T_j(P)=\sigma(n)-nH_j=\sigma(A)+\alpha_jP .
\end{equation}
We abbreviate \(T_j(P)\) to \(T_j\) when \(P\) is fixed.
All integers up to \(K+1\) divide \(A\), so the first \(j+1\) divisors of
\(n\) in decreasing order are \(n,n/2,\ldots,n/(j+1)\).
After \(j\) deletions the last retained divisor is \(n/(j+1)>1\).
Thus \(T_j\in\sums(n)\), and \(T_j-T_{j+1}=n/(j+1)>0\) for \(j<K\).

For \(1\le i\le K\), we have \(4i\le y\), hence \(4i\mid A\).
Consequently \(AH_j\) is an integer divisible by \(4\).
Also \(\sigma(A)\) is odd. Indeed, the divisor sum of an odd prime
to an even power is odd, as is that of any power of \(2\). Since
\(\alpha_j=A(R-H_j)\) and \(H_j\le H_K\le1+U/4\), \eqref{gap}
gives \(\alpha_j>0\). Using \(P\equiv1\pmod4\), we obtain
\begin{equation}\label{twofacts}
 T_j\equiv2\pmod4,\qquad
 \frac{T_j}{n}=R(1+1/P)-H_j\ge R-1-U/4>2 .
\end{equation}

\section{The cost of changing the residue}\label{sec:loss}

Call \((P,j,m)\) a \emph{collision} if \(P\in\cands\), \(1\le j\le K\),
\(1\le m<AP\) and \(T_j(P)\in\sums(m)\).
With \(n=AP\), every collision satisfies
\begin{equation}\label{demand}
 \frac{T_j}{m}>\frac{T_j}{n}\ge R-1-U/4 .
\end{equation}
To bound the left side we allow every small prime and every prime of
\(m\), each to arbitrary exponent. Put
\[
 V(m)=\sum_{\substack{p\mid m\\p>y}}\frac1p,\qquad
 F(m)=W(y)\prod_{\substack{p\mid m\\p>y}}(1-1/p)^{-1}.
\]
Expanding \(F(m)\) gives \(1/a\) once for each positive integer \(a\)
for which every prime factor \(p\) satisfies \(p\le y\) or \(p\mid m\). This includes
every divisor of \(m\) and every integer up to \(y\). In particular,
\begin{equation}\label{product}
 \frac{\sigma(m)}m\le F(m),\qquad
 L\le H_y\le W(y)\le F(m)\le W(y)\exp(2V(m)),
\end{equation}
using \(-\log(1-1/p)\le2/p\).

We will use two kinds of loss. First, if \(1\le d\le y\) and \(d\nmid m\), then
\begin{equation}\label{missing}
 \frac{\sigma(m)}m\le F(m)-\frac{F(m)}d .
\end{equation}
Indeed, multiplication by \(d\) maps the allowed denominators bijectively
onto the allowed multiples of \(d\). None of those multiples divides \(m\).

Second, a shifted prefix \(T\in\sums(m)\) ending at \(c\) satisfies
\[
 \frac{T}{m}=\sum_{\substack{a\mid m\\m/a\le c}}\frac1a .
\]
If \(m/i\) was deleted then \(m/i>c\). For every \(a<i\), either
\(a\nmid m\) or \(m/a>m/i>c\), so \(a\) cannot occur in this sum.
For \(1\le u\le y\) with \(u<i\) we therefore have
\begin{equation}\label{harmonic}
 \frac{T}{m}\le F(m)-H_u .
\end{equation}
We can subtract the \emph{whole} harmonic sum because all those denominators
occur in \(F(m)\), including the ones that never divided \(m\).

\begin{obstruction}[The obstruction modulo \(4\)]\label{lem:loss}
For all sufficiently large integers \(y\), every collision \((P,j,m)\)
with \(V(m)\le\sqrt U/L\) satisfies
\[
 2^{v_2(m)}>\sqrt L\qquad\text{and}\qquad 4\nmid\sigma(m).
\]
\end{obstruction}
\begin{proof}
Fix such a collision. Since \(V(m)=o(1)\), \eqref{product} gives
\(0\le F(m)-W(y)\ll W(y)V(m)\ll\sqrt U\).
Thus \(F(m)=R+O(\sqrt U)\) by \eqref{gap}, uniformly in \(P,j,m\).
Write \(s=v_2(m)\), so \(2^s\mid m\) and \(2^{s+1}\nmid m\).

\emph{Small powers of two.}
If \(2^s\le\sqrt L\), apply \eqref{missing} with
\(d=2^{s+1}\le2\sqrt L\le y\). The loss is at least \(L/(2\sqrt L)\).
Hence
\[
 \frac{T_j}{m}\le\frac{\sigma(m)}m\le R+O(\sqrt U)-\tfrac12\sqrt L ,
\]
contrary to \eqref{demand} since \(U=o(\sqrt L)\).
This proves the first assertion without using any congruence.

\emph{Large powers of two.}
We now know that \(2^s>\sqrt L\). Suppose \(4\mid\sigma(m)\).
By \eqref{twofacts}, the deleted divisors sum to
\(\sigma(m)-T_j\equiv2\pmod4\). At least one of them, say \(m/i\),
is not divisible by \(4\). Hence \(v_2(i)\ge s-1\), so
\(i\ge2^{s-1}>\sqrt L/2\).
Take \(u=\lfloor\sqrt L/2\rfloor\) in \eqref{harmonic}.
Since \(1\le u\le y\) and \(H_u\ge\log(u+1)\ge U/2-\log2\),
\[
 \frac{T_j}{m}\le R+O(\sqrt U)-\tfrac12 U+\log2 .
\]
This contradicts \eqref{demand}, whose allowance for the loss is
only \(1+U/4\), since \(\sqrt U=o(U)\).
\end{proof}

\section{Counting collisions with exceptional integers}\label{sec:exceptions}

Put \(\bases=\{v^2,2v^2:v\ge1,\ v\in\ZZ\}\).
For odd primes \(p\), the integer \(\sigma(p^a)\) is even precisely
when \(a\) is odd. By multiplicativity, if \(4\nmid\sigma(m)\), at
most one odd prime occurs in \(m\) to odd exponent. Removing one copy
of this prime, if present, and considering the parity of the exponent of
\(2\) gives
\begin{equation}\label{forms}
 m\in\bases\qquad\text{or}\qquad m=bq,\quad b\in\bases,\quad
 q\ \text{an odd prime}.
\end{equation}
At this stage \(q\) may divide \(b\).

Put a positive integer \(m\le N\) in \(\exc\) if it meets any of the
following three conditions.
\[
 V(m)>\sqrt U/L,\qquad m\in\bases,\qquad
 m=bq\ \text{as in \eqref{forms} with } b>N^{1/4}.
\]
Lemma~A in Appendix~\ref{app:moment}, with \(c=20\) and \(Z=N\),
bounds the first count by \(NA^{-20}\). The second count is \(O(\sqrt N)\).
Allowing \(q\) to be any positive integer, the third is at most
\[
 N\sum_{\substack{b\in\bases\\b>N^{1/4}}}\frac1b
 \ll N\sum_{v>N^{1/8}/\sqrt2}\frac1{v^2}\ll N^{7/8}.
\]
Since \(A^{20}=o(N^{1/8})\) by \eqref{scales}, we have
\(|\exc|\ll NA^{-20}\).

\step{Counting exact equalities}
Let \(\cands_1\) consist of those \(P\in\cands\) for which some
collision \((P,j,m)\) has \(m\in\exc\). The set \(\exc\) is independent
of \(P\). For fixed \(m\in\exc\), \(T\in\sums(m)\) and \(1\le j\le K\),
the equation \(\sigma(A)+\alpha_jP=T\) determines at most one \(P\),
since \(\alpha_j>0\). There are at most \(\tau(m)\) possible cutoffs.
Even ignoring \(m<AP\), we get
\[
 |\cands_1|\le K\sum_{m\in\exc}\tau(m).
\]
To estimate this sum, let \(\tau_4(m)\) count ordered factorizations of
\(m\) into four positive integers. Distributing a prime exponent \(e\)
among the four factors gives \(\binom{e+3}{3}\) choices. Since
\(\binom{e+3}{3}-(e+1)^2=e(e-1)(e+1)/6\ge0\), multiplicativity gives
\(\tau(m)^2\le \tau_4(m)\). Fixing the first three factors gives
\[
 \sum_{m\le N}\tau(m)^2\le\sum_{abc\le N}\left\lfloor\frac{N}{abc}\right\rfloor
 \le NH_N^3 .
\]
By Cauchy--Schwarz,
\(\sum_{m\in\exc}\tau(m)\le|\exc|^{1/2}(NH_N^3)^{1/2}\).
Using \eqref{scales} we obtain
\begin{equation}\label{badone}
 |\cands_1|\ll KNA^{-10}(\log N)^{3/2}
 \ll\frac{KX}{A^6}=o\!\left(\frac X{\log X}\right),
\end{equation}
since \(N=2AX\) and \(K/A^4\to0\).

\section{An equation in two primes}\label{sec:equation}

Consider a collision \((P,j,m)\) with \(P\in\cands\setminus\cands_1\).
Then \(m\notin\exc\), since otherwise this very collision would put
\(P\) in \(\cands_1\). In particular \(V(m)\le\sqrt U/L\), so
Lemma~\ref{lem:loss} gives \(4\nmid\sigma(m)\). By \eqref{forms}
and the two other exclusions in the definition of \(\exc\),
\[
 m=bq,\qquad b\in\bases,\qquad b\le N^{1/4},\qquad q\ \text{an odd prime}.
\]

\step{Two blocks of divisors}
For every positive integer \(a\le\sqrt N\),
\begin{equation}\label{small}
 \sigma(a)\le aH_a\le \sqrt N(1+\log N)<X ,
\end{equation}
since \(\sqrt{2A/X}\,(1+\log N)\to0\).
If \(q\le N^{1/4}\) then \(m\le\sqrt N\), which would imply
\(T_j\le\sigma(m)<X\) despite \(T_j>2n\ge2X\) by \eqref{twofacts}.
Thus \(q>N^{1/4}\ge b\). In particular \(q\nmid b\).

The divisors of \(m\) therefore occur in two consecutive blocks.
First come all divisors of \(b\), ending at \(b\), then the same
divisors multiplied by \(q\), starting at \(q\). Since \(q\le m<n\),
\begin{equation}\label{blocks}
 \sigma(b)+q<X+n\le 2n<T_j .
\end{equation}
The prefix must include \(q\) and at least one more term of the
second block. Dividing its terms in that block by \(q\) gives
a prefix of the divisors of \(b\) containing \(1\) and at least one
larger divisor. Hence \(b>1\) and the sum \(\beta\) of this prefix
belongs to \(\sums(b)\). Taking just \(q\) would have given \(\beta=1\).

Now \(T_j=\sigma(b)+\beta q\). Comparing with \eqref{targets} gives
\begin{equation}\label{line}
 \alpha_j P=\beta q+\delta,\qquad
 \delta=\sigma(b)-\sigma(A)\in\ZZ .
\end{equation}
We separate the case of zero offset, since the sieve for
\(\delta\ne0\) relies on two distinct forbidden residue classes.

\step{Zero offset}
When \(\delta=0\), equation \eqref{line} forces the two primes to
coincide. Indeed, \(P\mid \beta q\) and \(0<\beta\le\sigma(b)<X\le P\), so
\(P\mid q\). We get \(q=P\), \(\beta=\alpha_j\) and \(b<A\) by \(bq<AP\).
It follows that
\begin{equation}\label{zero}
 \sigma(b)=\sigma(A),\qquad \sigma(b)-\beta=AH_j .
\end{equation}
Since \(\beta\) is a shifted prefix, \(\sigma(b)-\beta\) is obtained by summing
the divisors of \(b\) from the largest down to some cutoff, possibly
taking no terms. We show that \(AH_j\) lies strictly between two
consecutive such sums.

As \(b<A\), at most \(\log b/\log y\) distinct primes exceeding \(y\)
divide \(b\). Hence \(V(b)\le\log b/(y\log y)\ll1/L\) by \eqref{scales}.
Equations \eqref{gap}, \eqref{product} and \eqref{zero} imply
\[
 R<\frac{A}{b}R=\frac{\sigma(b)}b\le F(b)\le R+O(1),
 \qquad 0<\frac Ab-1\ll\frac1L .
\]
Here the second bound follows on dividing by \(R\asymp L\).
Every integer from \(1\) to \(K+1\) must divide \(b\). Otherwise
\eqref{missing} deducts at least \(L/(K+1)\to\infty\) from \(F(b)\),
forcing \(\sigma(b)/b<R\), a contradiction.

It follows that the sums of the largest \(j\) and \(j+1\) divisors of
\(b\) are \(bH_j\) and \(bH_{j+1}\).
Uniformly for \(1\le j\le K\),
\[
 0<\left(\frac Ab-1\right)H_j\ll\frac UL
      =o\!\left(\frac1{K+1}\right).
\]
In particular, \((A/b-1)H_j<1/(j+1)\). Multiplying by \(b\) and
adding \(bH_j\) gives the promised gap
\[
 bH_j<AH_j<bH_{j+1},
\]
which contradicts \eqref{zero}.

\step{Nonzero offset}
Let \(\cands_2\) consist of those \(P\in\cands\setminus\cands_1\)
with at least one remaining collision. Fix \(j,b,\beta\) as above.
The offset \(\delta\) is now nonzero and may have either sign.
To apply Lemma~B of Appendix~\ref{app:sieve}, put \(Y=N/b\). Then
\[
 q=m/b<n/b\le Y,\qquad N^{3/4}\le Y\le N .
\]
Since \(A,b\le N^{1/4}\), both \(\sigma(A)\) and \(\sigma(b)\)
are less than \(X\) by \eqref{small}. Thus
\(\alpha_j,\beta,|\delta|<X\), giving
\(2\alpha_j\beta|\delta|<2X^3\le N^4\).
Also \(P\ge X>N^{1/4}\) and \(q>N^{1/4}\), so both primes exceed
the sieve limit \(z\). Write \(\nu(j,b,\beta)\) for the number of prime
pairs \((q,P)\) satisfying \eqref{line} with \(z<q\le Y\) and \(P>z\).
Lemma~B with \(\alpha=\alpha_j\) gives
\[
 \nu(j,b,\beta)\le c_0\frac{N}{b}\,\frac{(\log\log N)^4}{(\log N)^2}
\]
with the same absolute constant \(c_0\) for all \(j,b,\beta\).

There are at most \(\tau(b)\) choices for \(\beta\). On prime powers,
\(2a+1\le(a+1)^2\), so \(\tau(v^2)\le\tau(v)^2\). Also
\(\tau(2v^2)\le2\tau(v^2)\). The four-factor bound from
Section~\ref{sec:exceptions} now gives
\[
 \sum_{b\in\bases}\frac{\tau(b)}b
 \le 2\sum_{v\ge1}\frac{\tau(v)^2}{v^2}
 \le 2\sum_{v\ge1}\frac{\tau_4(v)}{v^2}
 =2\left(\sum_{a\ge1}\frac1{a^2}\right)^4<\infty .
\]
Summing over all \(j,b,\beta\), with repetitions allowed, we conclude that
\begin{equation}\label{badtwo}
 |\cands_2|\ll KN\frac{(\log\log N)^4}{(\log N)^2}
 \ll \frac{KX(\log A)^4}{A^3}=o\!\left(\frac X{\log X}\right).
\end{equation}
Indeed, \eqref{scales} reduces the last step to
\(K(\log A)^4/A\to0\), and \(K\le(\log A)^{1/4}\).

\step{One prime works for all \(K\) targets}
By \eqref{candidates}, \eqref{badone} and \eqref{badtwo},
\(|\cands_1|+|\cands_2|<|\cands|\) for all sufficiently large \(y\).
Both counts already include every \(j\le K\). Choose a single
\(P\in\cands\setminus(\cands_1\cup\cands_2)\) and put \(n=AP\).
The \(K\) distinct values \(T_j-1\) are all new at \(n\).
Taking \(y\) large enough that \(K\ge k\) proves the theorem.\hfill\(\square\)

\appendix
\section{An exponential moment for the large prime factors}\label{app:moment}

\begin{moment}
For every fixed \(c>0\) there is a \(y_0(c)\) such that for every integer
\(y\ge y_0(c)\) and every real \(Z\ge1\),
\[
 \#\{1\le m\le Z: V(m)>\sqrt U/L\}\le ZA^{-c}.
\]
\end{moment}

\begin{proof}
Put \(\lambda=yL/2\) and \(a_p=\exp(\lambda/p)-1\ge0\).
For each positive integer \(m\le Z\) we have
\[
 \exp(\lambda V(m))
 =\prod_{y<p\le Z}\bigl(1+a_p\mathbf 1_{p\mid m}\bigr).
\]
In the expansion, a set of primes with product \(d\) contributes only
at multiples of \(d\). There are at most \(Z/d\) such integers.
Since every coefficient is nonnegative,
\[
 \sum_{1\le m\le Z}\exp(\lambda V(m))
 \le Z\prod_{y<p\le Z}\left(1+\frac{a_p}{p}\right)
 \le Z\exp\left(\sum_{y<p\le Z}\frac{a_p}p\right).
\]
For \(t\ge0\) we have \(e^t-1\le te^t\).
Here \(e^{\lambda/y}=e^{L/2}=\sqrt y\), while integral comparison gives
\(\sum_{a>y}a^{-2}\le\int_y^\infty t^{-2}\,dt=1/y\).
Extending the bound to all integers above \(y\) thus gives
\[
 \sum_{y<p\le Z}\frac{a_p}p
 \le \lambda e^{\lambda/y}\sum_{a>y}a^{-2}
 \le \frac{\lambda\sqrt y}{y}=\tfrac12\sqrt y\,L .
\]
Each \(m\) counted in the lemma contributes more than
\(\exp(y\sqrt U/2)\) to the moment. Thus the count is at most
\[
 Z\exp\bigl(-\tfrac12y\sqrt U+\tfrac12\sqrt y\,L\bigr).
\]
Since \(\log A\ll y\), \(\sqrt y\,L=o(y)\) and \(\sqrt U\to\infty\),
the exponent is at most \(-c\log A\) for \(y\) sufficiently large
in terms of \(c\) alone.
\end{proof}

\section{A uniform sieve for two primes}\label{app:sieve}

\begin{sieve}
There are absolute constants \(c_0>0\) and \(N_0\) with the following
property. For any real \(N\ge N_0\), put
\[
 h=\lceil10\log\log N\rceil,\qquad z=N^{1/(8h)} .
\]
For every real \(Y\) with \(N^{3/4}\le Y\le N\), all positive integers
\(\alpha,\beta\), and every nonzero integer \(\delta\) satisfying
\(M=2\alpha\beta|\delta|\le N^4\), we have
\[
 \#\{(q,P)\in\pp^2:z<q\le Y,\ P>z,\ \alpha P=\beta q+\delta\}
 \le c_0Y\frac{(\log\log N)^4}{(\log N)^2}.
\]
\end{sieve}

\begin{proof}
Let \(\sieving=\{p\in\pp:p\le z,\ p\nmid M\}\).
For \(p\in\sieving\), the prime \(q\) must avoid two residue classes,
\[
 0,\qquad -\delta\beta^{-1}\pmod p .
\]
Indeed \(p<q,P\) and \(p\nmid\alpha\), so \(p\) divides neither \(q\)
nor \(\beta q+\delta=\alpha P\).
The inverse exists because \(p\nmid\beta\), and the classes are
distinct because \(p\nmid\delta\). Also \(2\mid M\), so all the primes
in \(\sieving\) are odd. Each \(q\) determines at most one \(P\).
It suffices to bound the size of the set \(\Omega\) of positive integers
\(Q\le Y\) avoiding all these classes.

\step{Counting intersections}
For \(J\subseteq\sieving\) put \(r_J=\prod_{p\in J}p\),
\(x_J=\prod_{p\in J}(2/p)=2^{|J|}/r_J\), with empty products equal to \(1\).
Let \(I_J\) count \(1\le Q\le Y\) hitting a forbidden class for every
\(p\in J\). By the Chinese remainder theorem the simultaneous conditions
select exactly \(2^{|J|}\) classes modulo \(r_J\).
Write \(\lfloor Y\rfloor=u r_J+v\) with \(0\le v<r_J\).
Each class occurs \(u\) or \(u+1\) times, and \(u\le Y/r_J<u+1\).
Summing the errors over the classes gives
\[
 |I_J-Yx_J|\le 2^{|J|}.
\]

\Needspace{9\baselineskip}
\step{Even and odd truncations}
Suppose \(Q\) hits a forbidden class for exactly \(t\ge1\) primes.
By Pascal's identity its weight in inclusion--exclusion through order
\(a\) is
\[
 \sum_{i=0}^a(-1)^i\binom ti=(-1)^a\binom{t-1}a ,
\]
with binomial coefficients taken as zero out of range. For \(t=0\)
the weight is \(1\). Thus even orders give upper bounds for avoidance
and odd orders give lower bounds. Summing over \(Q\), we obtain
\[
 |\Omega|\le\sum_{\substack{J\subseteq\sieving\\|J|\le2h}}(-1)^{|J|}I_J .
\]
Replacing \(I_J\) by \(Yx_J\) gives \(YE_{2h}\), where
\(E_a=\sum_{J\subseteq\sieving,\,|J|\le a}(-1)^{|J|}x_J\).

At order \(2h\), the products \(r_J\) are distinct, squarefree and at
most \(z^{2h}=N^{1/4}\), with \(\tau(r_J)=2^{|J|}\). Consequently
\begin{equation}\label{floor}
 |\Omega|\le YE_{2h}+\sum_{d\le N^{1/4}}\tau(d)
 \le YE_{2h}+N^{1/4}(1+\log N),
\end{equation}
where the last step uses
\(\sum_{d\le T}\tau(d)=\sum_{a\le T}\lfloor T/a\rfloor\).

\step{The truncation error}
In a complete period modulo \(\prod_{p\in\sieving}p\), the density
of each intersection is \(x_J\) and the density of avoidance is
\(G=\prod_{p\in\sieving}(1-2/p)\). Applying both truncations there gives
\(E_{2h+1}\le G\le E_{2h}\). With \(\ell=2h+1\) and
\(w=\sum_{p\in\sieving}2/p\),
\[
 0\le E_{2h}-G\le E_{2h}-E_{2h+1}
 =\sum_{\substack{J\subseteq\sieving\\|J|=\ell}} x_J
 \le\frac{w^\ell}{\ell!}.
\]
Indeed, each product of \(\ell\) distinct terms occurs \(\ell!\) times
in the expansion of \(w^\ell\). By \eqref{mertens} and \(z\le N\),
\(w\le 2\log\log N+O(1)\le3\log\log N\). Integrating \(\log t\) from
\(1\) to \(\ell\) gives \(\ell!\ge(\ell/e)^\ell\). Since
\(\ell\ge20\log\log N\),
\begin{equation}\label{tail}
 E_{2h}-G\le(3e/20)^\ell\le e^{-\ell/2}\le(\log N)^{-10}.
\end{equation}

\step{The primes dividing the coefficients}
Since \(1-2/p\le(1-1/p)^2\),
\[
 G\le W(z)^{-2}\prod_{p\mid M}(1-1/p)^{-2}.
\]
Split the prime factors of \(M\) at \(\log N\). For the smaller
ones,
\[
 \prod_{\substack{p\mid M\\p\le\log N}}(1-1/p)^{-1}
 \le W(\log N)\ll\log\log N .
\]
Since \(M\le N^4\), at most \(4\log N/\log\log N\) prime factors
exceed \(\log N\). Each satisfies \(-\log(1-1/p)\le2/\log N\).
Together they contribute at most \(\exp(8/\log\log N)\) to the product
with exponent \(-1\). Squaring and using \eqref{mertens}, with
\(\log z=(\log N)/(8h)\to\infty\), gives
\[
 G\ll\frac{(\log\log N)^2}{(\log z)^2}
 \ll\frac{(\log\log N)^4}{(\log N)^2}.
\]
Finally, \eqref{floor} and \eqref{tail}, together with \(Y\ge N^{3/4}\),
give
\[
 \frac{|\Omega|}Y\le G+(\log N)^{-10}+N^{-1/2}(1+\log N).
\]
Both error terms are absorbed by the stated bound. All thresholds and
constants are independent of \(Y,\alpha,\beta,\delta\), including the sign of \(\delta\).
\end{proof}

\Needspace{18\baselineskip}
\pdfbookmark[1]{Formal statement and contributions}{verification}
\section*{Formal statement and contributions}

Goldbach marked
\href{https://www.goldbach.tech/problems/erdos/?lang=en&lemma=L-erdos-p468}{\texttt{L-erdos-p468}}
\texttt{ACCEPTED} on 12 December 2026
(\href{https://www.goldbach.tech/problems/erdos/api/records?before=1797077734596425-2&view=summary}{run~1797077734596425}).
The \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/232c7273b0a737b0f353cc5e3df70687fed1cc41/lean/Conjectures/Erdos/P468.lean}{Lean theorem \texttt{Conjectures.Erdos.P468}}
has no additional hypotheses.

\step{Equivalence of the statements}
Write \(\operatorname{Div}(n)\) for Lean's finite set of divisors.
The formal definition, in mathematical notation, is
\[
 D(n)=\left\{\ \sum_{\substack{d\in\operatorname{Div}(n)\\1<d\le c}}d
           \ \middle|\ c>1,\ c\mid n\ \right\}.
\]
For \(n\ge1\) the possible cutoffs \(c\) are exactly the entries \(d_i\)
in our list. Each is included in its own sum. Thus \(D(n)=D_n\),
including \(D(1)=\varnothing\). The statement in Lean is
\[
 \forall k\in\mathbb N\ \exists n\in\mathbb N,\qquad
 k\le\bigl|\{s\in D(n):\forall m\in\mathbb N,\ m<n\Rightarrow s\notin D(m)\}\bigr| .
\]
Both formulations count distinct values. Lean includes \(0\) in
\(\mathbb N\). Although \(\operatorname{Div}(0)=\varnothing\), the
cutoff \(c=2\) satisfies \(2\mid0\), so \(D(0)=\{0\}\). This cannot
exclude a positive prefix. The case \(k=0\) is immediate. Conversely,
applying the formal theorem with \(\max(k,2)\) forces \(n\ge2\), since
\(0\) contributes only one value and \(1\) none.

\step{Provenance}
Wen Zhang selected the problem and coordinated the checks and the
submission of the Lean proof to Goldbach. The text of this paper is
primarily AI-generated. OpenAI's GPT-6.3 Astra, working in Codex,
generated the mathematical proof and formalized it in Lean~4 with
Mathlib.

Anthropic's Claude (Opus 5.5) and Google's Gemini Carbon each reviewed
the main argument and both appendices in an earlier draft. Neither
reported a mathematical gap. Both checked that the theorem agreed with
the supplied Lean statement. Claude also compared the extracted Lean
statement with the frozen Goldbach Research Desk statement. Their
comments led to changes in notation and exposition. Claude and Gemini
then separately rechecked the revised manuscript.

\step{Verification}
Goldbach's \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/commit/df2db6a8bc001c61991d1d22bd680b11e1b87a1a}{automated verification}
included kernel replay and a check against the prescribed statement.
The AI reviews and automated verification do not constitute human peer
review. Version~3 adds a discussion of the least-preimage questions,
based on the cited prior work; it is not part of the Goldbach-verified
Lean theorem. The new discussion was prepared with ChatGPT assistance.

\Needspace{6\baselineskip}
\pdfbookmark[1]{References}{references}

\end{document}